\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amssymb,amsmath,amsthm}
\usepackage{booktabs}
\usepackage{float}
\usepackage{tikz}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={An explicit upper bound for the rigidity percolation threshold of the triangular lattice},pdfauthor={Kish.}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\Pp}{\mathbb{P}_p}
\newcommand{\prig}{p_c^{\mathrm{rig}}}
\newcommand{\Own}{\mathrm{Own}}
\newcommand{\LB}{\mathrm{LB}}
\newcommand{\cl}[1]{\langle #1\rangle}
\newcommand{\codeurl}{\url{https://github.com/kishworlds/rigidity-percolation-bound}}

\title[An explicit upper bound for rigidity percolation]{An explicit upper bound for the rigidity percolation threshold of the triangular lattice}
\author{Kish.}
\address{Independent. ORCID: \href{https://orcid.org/0009-0000-6582-2054}{0009-0000-6582-2054}}
\date{December 22, 2026}

\begin{document}

\begin{abstract}
In generic rigidity percolation on the triangular lattice, each bond is present independently with probability $p$,
and one asks for an infinite cluster that is rigid as a bar-and-joint framework in generic position. Holroyd (1998)
proved that the critical probability $\prig$ satisfies $p_c<\prig<1$, where $p_c=2\sin(\pi/18)$ is the connectivity
threshold; numerically $\prig\approx 0.660$. We prove the explicit bound $\prig<0.9426$. The proof is a one-step renormalization: a block event on two adjacent
rhombi of side $4$, which glues rigidly across shared rhombi by a planar topological lemma, defines a $1$-independent
bond percolation model on $\Z^2$, to which we apply the theorem of Balister, Johnston, Savery and Scott that such
models percolate when every edge is open with probability greater than $0.8457$. The probability of the block event
is bounded below by an explicit polynomial obtained from a certificate of $18{,}049{,}990$ disjoint cylinder events,
each checked by two independently written programs.
\end{abstract}

\maketitle

\section{Introduction}

Let $\T$ be the triangular lattice, with vertex set $\{a(1,0)+b(\frac12,\frac{\sqrt3}{2}):a,b\in\Z\}$ and an edge (a
\emph{bond}) between any two vertices at Euclidean distance $1$. In bond percolation with parameter $p$ every bond is
open independently with probability $p$; write $K$ for the random set of open bonds and $\Pp$ for its law. Following
Holroyd \cite{Hol98}, a finite graph is \emph{rigid} if its generic embeddings in $\R^2$ admit only rigid motions,
an infinite graph is rigid if each of its finite subgraphs is contained in a finite rigid subgraph of it, a \emph{rigid
component} is a maximal rigid subgraph, and the rigidity critical probability is
\[
\prig=\prig(\T)=\sup\{p:\ \Pp(K\text{ has an infinite rigid component containing the origin})=0\}
\]
(this is $p_r^{(2)}(\T)$ in the notation of \cite{Hol98}). Holroyd proved $\prig<1$ \cite[Theorem~4.1]{Hol98} and
$p_c<\prig$ \cite[Theorem~7.1]{Hol98}, where $p_c=2\sin(\pi/18)=0.3473\ldots$ is the connectivity threshold of $\T$
\cite{Wie81}. Numerical estimates place $\prig$ near $0.660$: Jacobs and Thorpe \cite{JT96} found
$0.66020\pm0.0003$ (the value quoted in \cite{Hol98}), Javerzat and Notarmuzi \cite{JN} report $0.6602741(4)$, and
Lu, Song, Shi, Li and Deng \cite{LSSLD} report $0.6602778(10)$; the last two estimates differ slightly beyond their
stated errors.

The proof of $\prig<1$ in \cite{Hol98} is a block argument combined with the domination theorem of Liggett, Schonmann
and Stacey \cite{LSS} (as stated in \cite[Theorem~4.2]{Hol98}); it shows that a suitable $p<1$ exists but gives no
value. To our knowledge no explicit upper bound has been published: \cite{Hol98,Hol01}, the survey of
H\"aggstr\"om and Jonasson \cite[Section~16]{HJ06}, which records $p_c<\prig<1$ and the simulated value, and the
introduction of \cite{JN}, which says that ``rigorous results are rather scarce'', give none. Our result is:

\begin{theorem}\label{thm:main}
$\prig(\T)<0.9426$.
\end{theorem}

The bound is far from the numerical value; its interest is that it is explicit, and that the method has room to
improve (Remark~\ref{rem:mc}). The proof has three parts. Section~\ref{sec:blocks} defines a block event $E_\ell$ for
each edge $\ell$ of $\Z^2$, depending only on the bonds of two adjacent rhombi of side $L$; these events form a
$1$-independent model on $\Z^2$. Section~\ref{sec:glue} proves that the rigid graphs witnessing two events $E_\ell$,
$E_{\ell'}$ with $\ell\cap\ell'\neq\emptyset$ share at least two vertices, so that an infinite path of the block model
gives an infinite rigid graph (Section~\ref{sec:renorm}). The comparison theorem of Balister, Johnston, Savery and
Scott \cite[Theorem~1.3]{BJSS} (theorem numbers of \cite{BJSS} refer to arXiv:2206.12335v2) then gives $\prig\le p$ as soon as $\Pp(E_\ell)>0.8457$, and Section~\ref{sec:comp}
shows by a certified computation that this holds for $L=4$ and $p=0.9426$. We use \cite{BJSS} as a black box; its
proof is itself computer-assisted (linear programs solved with Gurobi, with feasibility of the dual solutions
checked), and ends with the bound $0.8639$ of Balister, Bollob\'as and Walters \cite{BBW}.

With $L=3$ the certified lower bound $\LB_3$ is an explicit polynomial of degree $43$ and gives $\prig\le0.9761$
(Remark~\ref{rem:L3}). Under a further comparison theorem of K\"ohler-Schindler and Sulser \cite[Theorem~4]{KSS},
which is available only as a preprint, the same certificate gives $\prig\le0.933$ (Remark~\ref{rem:kss}).

\subsection*{How this proof was found}
The construction, the proofs, the programs and most of the text were produced by the AI system Claude (Anthropic),
working under the author's direction.

\subsection*{Computations}
Section~\ref{sec:comp} rests on a finite computation. A search program decomposes the block event into disjoint cylinder
events and writes the decomposition to a file (the certificate). Two checking programs, which share no code with the
search program or with each other, read the certificate, check that every cylinder it calls good lies in the event,
and count the cylinders; they print the same table. The final inequality is evaluated in exact rational arithmetic, again by two
separate scripts. Programs, certificates, outputs, and a table giving for each number of this paper the program and
output that print it: \codeurl. The software used is listed in the Software Declaration at the end.

\section{Rigidity facts}\label{sec:rigidity}

We use the definitions and notation of \cite{Hol98}: a graph is a set of edges, $V(E)$ is its vertex set,
$\cl{E}$ is the two-dimensional rigidity closure of a finite graph $E$, and $E$ is rigid if and only if
$\cl{E}=\binom{V(E)}{2}$ \cite[Section~6]{Hol98}. A finite graph $E$ is \emph{independent} if every nonempty
$F\subseteq E$ satisfies $|F|\le 2|V(F)|-3$. We need three facts from \cite{Hol98}.

\begin{enumerate}
\item[(R1)] \cite[Proposition~2.4 and Meta-proposition~3.1]{Hol98} If $A,B$ are (possibly infinite) rigid graphs
  and $|V(A)\cap V(B)|\ge2$, then $A\cup B$ is rigid.
\item[(R2)] \cite[Theorem~6.3]{Hol98} (from Laman) For finite $E$, $\cl{E}$ consists of $E$ and all pairs $e$ for which
  some independent $F\subseteq E$ has $F\cup\{e\}$ not independent. Also $\cl{A}\subseteq\cl{B}$ when $A\subseteq B$
  \cite[Lemma~6.1]{Hol98}.
\item[(R3)] \cite[Proposition~6.6]{Hol98} If $|V(A)\cap V(B)|\le1$ then
  $\cl{A\cup B}\subseteq\binom{V(A)}{2}\cup\binom{V(B)}{2}$.
\end{enumerate}

\begin{lemma}\label{lem:2conn}
A finite rigid graph $H$ with $|V(H)|\ge3$ is $2$-connected.
\end{lemma}

\begin{proof}
If $H$ were disconnected or had a cut vertex, we could write $H=A\cup B$ with $|V(A)\cap V(B)|\le1$ and vertices $x\in V(A)\setminus V(B)$, $y\in V(B)\setminus V(A)$. By
(R3), $\{x,y\}\notin\cl{H}$, so $H$ is not rigid.
\end{proof}

The next lemma is how rigidity is certified in Section~\ref{sec:comp}. For a finite graph $H$ with vertex set $W$
and a map $r\colon W\to\Z^2$, the \emph{rigidity matrix} $M_r(H)$ has a row for each edge $\{x,y\}\in H$, with entries
$r(x)-r(y)$ in the two columns of $x$, $r(y)-r(x)$ in the two columns of $y$, and $0$ elsewhere.

\begin{lemma}\label{lem:rank}
Let $H$ be a finite graph with vertex set $W$, $|W|=n\ge2$, let $r\colon W\to\Z^2$ and let $q$ be a prime. If
$M_r(H)$ has rank $2n-3$ over $\mathbb F_q$, then $H$ is rigid.
\end{lemma}

\begin{proof}
Work over $\mathbb F_q$ and write $J(x,y)=(-y,x)$. The vectors $t_1=((1,0))_{v\in W}$, $t_2=((0,1))_{v\in W}$ and
$t_3=(J r(v))_{v\in W}$ are orthogonal to every row, since
$(r(x)-r(y))\cdot(Jr(x)-Jr(y))=0$. For $U\subseteq W$ on which $r$ is not constant modulo $q$, the restrictions of
$t_1,t_2,t_3$ to the columns of $U$ are linearly independent (if $t_3=\alpha t_1+\beta t_2$ on $U$ then $r$ is constant
on $U$). Choose a set $F\subseteq H$ of $2n-3$ edges whose rows are linearly independent. Let $\emptyset\neq F'\subseteq
F$. The rows of $F'$ are nonzero, so $r$ is not constant on $V(F')$, and they are supported on the $2|V(F')|$ columns of
$V(F')$ and orthogonal to three independent vectors there; hence $|F'|\le2|V(F')|-3$. So $F$ is independent. If
$|V(F)|<n$ then $|F|=2n-3>2|V(F)|-3$, which is impossible; so $V(F)=W$. For any pair $e=\{x,y\}\subseteq W$ not in
$F$, the graph $F\cup\{e\}$ has $2n-2$ edges on $n$ vertices, so it is not independent, and (R2) gives $e\in\cl{F}$.
Thus $\cl{F}=\binom W2$, and $\cl{H}\supseteq\cl{F}$ by (R2), so $H$ is rigid.
\end{proof}

\section{The block events}\label{sec:blocks}

We use the coordinates $(a,b)\in\Z^2$ of the vertex $a(1,0)+b(\frac12,\frac{\sqrt3}2)$. The neighbours of $(a,b)$
are $(a,b)\pm(1,0)$, $(a,b)\pm(0,1)$, $(a,b)\pm(1,-1)$. Every bond is of exactly one of the forms
\[
\{(a,b),(a+1,b)\},\qquad \{(a,b),(a,b+1)\},\qquad \{(a+1,b),(a,b+1)\}
\]
(horizontal, vertical, diagonal), and we call $(a,b)$ its \emph{base}. Thus each bond has exactly one base. The map
$\sigma(a,b)=(b,a)$ is an automorphism of $\T$; it exchanges horizontal and vertical bonds, maps diagonal bonds to
diagonal bonds, and maps the base of a bond to the base of its image.

Fix an integer $L\ge2$. To avoid confusion with bonds of $\T$, we call the vertices of $\Z^2$ \emph{sites} and its
edges \emph{links}. For a site $z=(i,j)$ let
\begin{gather*}
S_z=[iL,(i+1)L]\times[jL,(j+1)L],\\
\Own(z)=\{\text{bonds with base in }\{iL,\dots,(i+1)L-1\}\times\{jL,\dots,(j+1)L-1\}\}.
\end{gather*}
We call $S_z$ a \emph{square}; in the plane it is a closed rhombus. The sets $\Own(z)$, $z\in\Z^2$, partition the
bonds of $\T$, each has $3L^2$ bonds, and every bond of $\Own(z)$ has both endpoints in $S_z$. For a link
$\ell=\{z,z'\}$ put $Q_\ell=S_z\cup S_{z'}$ (a closed parallelogram) and $\Own(\ell)=\Own(z)\cup\Own(z')$, which has
$6L^2$ bonds. The link $\ell$ is \emph{horizontal} if $z'-z=\pm(1,0)$ and \emph{vertical} otherwise.

A \emph{path} in $\T$ is a sequence of distinct vertices in which consecutive vertices are joined by a bond, together
with these bonds; in particular a path passes through each of its vertices once.
For a square $S=[a_0,a_0+L]\times[b_0,b_0+L]$, an \emph{H-crossing} of $S$ is a path in $\T$ whose vertices all lie in
$[a_0,a_0+L]\times[b_0+1,b_0+L-1]$, whose first vertex has $a=a_0$ and whose last vertex has $a=a_0+L$. A
\emph{V-crossing} of $S$ is a path whose vertices all lie in $[a_0+1,a_0+L-1]\times[b_0,b_0+L]$, whose first vertex
has $b=b_0$ and whose last vertex has $b=b_0+L$. Note the margins: an H-crossing avoids the bottom and top rows of $S$,
a V-crossing avoids its left and right columns (Figure~\ref{fig:block}).

\begin{definition}\label{def:event}
For a link $\ell=\{z,z'\}$, let $E_\ell$ be the event that there is a finite rigid graph $H\subseteq K\cap\Own(\ell)$
that contains an H-crossing and a V-crossing of $S_z$ and an H-crossing and a V-crossing of $S_{z'}$. Such an $H$ is
a \emph{witness} for $E_\ell$. Let $\pi_L(p)=\Pp(E_\ell)$.
\end{definition}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x={(0.62cm,0cm)},y={(0.31cm,0.537cm)}]
  \fill[blue!12] (0,1)--(4,1)--(4,3)--(0,3)--cycle;
  \fill[red!14] (1,0)--(3,0)--(3,4)--(1,4)--cycle;
  \foreach \a in {0,...,7} \foreach \b in {0,...,3} {
    \draw[black!55] (\a,\b)--(\a+1,\b);
    \draw[black!55] (\a,\b)--(\a,\b+1);
    \draw[black!55] (\a+1,\b)--(\a,\b+1);
  }
  \draw[thick] (0,4)--(0,0)--(8,0);
  \draw[thick] (4,0)--(4,4);
  \draw[black!55,densely dashed] (0,4)--(8,4)--(8,0);
  \fill (8,4) circle (1.8pt);
  \node at (2,-0.75) {$S_z$};
  \node at (6,-0.75) {$S_{z'}$};
\end{tikzpicture}
\caption{The block $Q_\ell$ of a horizontal link $\ell=\{z,z'\}$ for $L=4$. Solid: the $96$ bonds of
$\Own(\ell)$ (thick: on the bottom and left sides of $S_z$ and $S_{z'}$); dashed: bonds on the top and right sides of
$Q_\ell$, which belong to other squares. Shaded in $S_z$: the
region of H-crossings (blue) and of V-crossings (red). The corner vertex $(2L,L)$ (dot) meets no bond of
$\Own(\ell)$.}\label{fig:block}
\end{figure}

\begin{lemma}\label{lem:model}
\textup{(i)} $E_\ell$ is an increasing event that depends only on the bonds in $\Own(\ell)$.
\textup{(ii)} $\pi_L(p)$ does not depend on $\ell$.
\textup{(iii)} The random set of links $\{\ell:E_\ell\text{ occurs}\}$ is a $1$-independent bond percolation model on
$\Z^2$ in the sense of \cite{BJSS}: if $\mathcal S_1,\mathcal S_2$ are sets of links such that no link of
$\mathcal S_1$ shares a site with a link of $\mathcal S_2$, then $(1_{E_\ell})_{\ell\in\mathcal S_1}$ and
$(1_{E_\ell})_{\ell\in\mathcal S_2}$ are independent.
\textup{(iv)} This model is positively associated.
\end{lemma}

\begin{proof}
(i) is clear from the definition (a witness stays a witness when bonds are added). (ii) Translations by
$L\Z^2$ and the automorphism $\sigma$ preserve $\Pp$, rigidity, the sets $\Own(\cdot)$ and squares, and map H-crossings
to H-crossings (translations) or H-crossings to V-crossings and back ($\sigma$); every link is mapped to a fixed
horizontal link by such a map. (iii) The events $E_\ell$, $\ell\in\mathcal S_i$, depend only on the bonds in
$\bigcup\{\Own(z):z\text{ a site of a link of }\mathcal S_i\}$, and these two sets of bonds are disjoint. (iv) Each
$1_{E_\ell}$ is an increasing function of independent bonds, so by the Harris--FKG inequality the law of
$(1_{E_\ell})_\ell$ is positively associated.
\end{proof}

\section{The gluing lemma}\label{sec:glue}

We now use the standard embedding of $\T$ in the plane, in which each bond is a closed segment of length $1$; two
distinct bonds meet at most in a common endpoint. A path or a finite graph is identified with the union of its bonds.
We use two facts from Maehara's note \cite{Mae84}.

\smallskip\noindent\textbf{Crossing fact} \cite[Lemma~2]{Mae84}. \emph{If $R$ is a closed parallelogram, a continuous
path in $R$ from its left side to its right side meets every continuous path in $R$ from its bottom side to its top
side.} (Maehara states this for a closed rectangle; apply an affine map. The paths need not be simple.)

\smallskip\noindent\textbf{Jordan curve theorem} \cite{Mae84}. \emph{The complement in $\R^2$ of a Jordan curve $J$
consists of two components, each of which has $J$ as its boundary.}

\begin{lemma}[Gluing]\label{lem:glue}
Let $\ell\neq\ell'$ be links with a common site $u$, and let $H$, $H'$ be witnesses for $E_\ell$ and $E_{\ell'}$. Then
$|V(H)\cap V(H')|\ge2$.
\end{lemma}

\begin{proof}
Applying $\sigma$ if necessary, we may assume that $\ell$ is horizontal; $\ell'$ is arbitrary. Write
$S=S_u=[a_0,a_0+L]\times[b_0,b_0+L]$. Let $P_A\subseteq H$ be an H-crossing of $S$, and $P_B\subseteq H'$ a V-crossing
of $S$ (it exists because $S$ is one of the two squares of $\ell'$, and a witness contains crossings of both kinds in
both squares; this is why Definition~\ref{def:event} asks for all four). Since $\ell$ is horizontal,
$Q_\ell=[a_0',a_0'+2L]\times[b_0,b_0+L]$ with $a_0'\in\{a_0-L,a_0\}$, so the bottom and top sides of $S$ lie on the
boundary of $Q_\ell$. We show $|V(H)\cap V(P_B)|\ge2$; suppose instead that $|V(H)\cap V(P_B)|\le1$.

\emph{Step 1: a single common point.} $P_A$ joins the left and right sides of $S$ and $P_B$ joins its bottom and top,
so they meet. A common point is a common vertex or lies on a common bond, and a common bond would give two common
vertices. Hence $V(P_A)\cap V(P_B)=V(H)\cap V(P_B)=\{w\}$ for a vertex $w$, and by the same argument $P_B\cap H=\{w\}$
as sets of points.

\emph{Step 2: $w$ is an inner vertex of both paths.} As $w\in P_B$, $a_0<a(w)<a_0+L$, while the end vertices of $P_A$
have $a\in\{a_0,a_0+L\}$; so $P_A$ has two bonds $\alpha_1,\alpha_2$ at $w$. As $w\in P_A$, $b_0<b(w)<b_0+L$; so $P_B$
has two bonds at $w$: $\beta_1$, on the side of its first vertex $z_1$ (with $b(z_1)=b_0$), and $\beta_2$, on the side
of its last vertex $z_2$. In particular $w$ lies in the interior of $S$, and no $\beta_i$ is a bond of $H$ (it would
give a second vertex of $H$ on $P_B$). Choose $\varepsilon>0$ smaller than the distance from $w$ to the boundary of $S$
and to every bond not containing $w$, and let $B$ be the open disc of radius $\varepsilon$ about $w$.

\emph{Step 3: $\beta_1$ and $\beta_2$ are separated by $\alpha_1\cup\alpha_2$.} $B\setminus(\alpha_1\cup\alpha_2)$ has
two components (open circular sectors). Suppose $\beta_1\cap B$ and $\beta_2\cap B$ meet the same component $\Sigma$,
at points $y_1,y_2$. Replace the part of $P_B$ between $y_1$ and $y_2$ (which passes through $w$) by a polygonal arc
in $\Sigma$. The resulting curve lies in $S$ and joins its bottom and top. It is disjoint from $P_A$: the remaining
parts of $P_B$ do not contain $w$ and $P_B\cap P_A=\{w\}$, and $\Sigma\cap P_A=\emptyset$ by the choice of
$\varepsilon$. This contradicts the crossing fact.

\emph{Step 4: $P_B\setminus\{w\}$ lies in the unbounded face of $H$.} Let $F_\infty$ be the unbounded component of
$\R^2\setminus H$. Since $H\subseteq Q_\ell$ and $\R^2\setminus Q_\ell$ is connected and unbounded,
$\R^2\setminus Q_\ell\subseteq F_\infty$. The vertex $z_1$ is not in $H$ (it would be a second common vertex, as
$b(z_1)<b(w)$), and it lies on the boundary of $Q_\ell$; a small disc about $z_1$ misses the closed set $H$ and meets
$\R^2\setminus Q_\ell$, so $z_1\in F_\infty$. The part of $P_B$ from $z_1$ to $w$, with $w$ removed, is connected,
misses $H$ (Step 1) and contains $z_1$, so it lies in $F_\infty$. The same holds for the part from $w$ to $z_2$. In
particular $\beta_1\cap B\setminus\{w\}$ and $\beta_2\cap B\setminus\{w\}$ lie in $F_\infty$.

\emph{Step 5: contradiction.} $H$ is rigid and contains $P_A$, which has at least $L+1\ge3$ vertices, so $H$ is
$2$-connected by Lemma~\ref{lem:2conn}. The bonds of $H$ at $w$ cut $B$ into open sectors; each sector misses $H$ and
so lies in one face of $H$. The radii $\beta_1\cap B$ and $\beta_2\cap B$ are not bonds of $H$, so they lie in sectors
$\Sigma_1,\Sigma_2$, and $\Sigma_1\neq\Sigma_2$ by Step 3, since $\alpha_1,\alpha_2$ are bonds of $H$ at $w$. By
Step 4, $\Sigma_1\cup\Sigma_2\subseteq F_\infty$. Pick $x_i\in\Sigma_i$ and a simple polygonal arc $A\subseteq
F_\infty$ from $x_1$ to $x_2$. Let $x_1'$ be the last point of $A$ on the segment $[w,x_1]$ and $x_2'$ the first point
of $A$ after $x_1'$ on $[w,x_2]$. Then $\gamma=[w,x_1']\cup A[x_1',x_2']\cup[x_2',w]$ is a simple closed polygon with
$\gamma\cap H=\{w\}$. Near $w$, $\gamma$ consists of two radii lying in $\Sigma_1$ and $\Sigma_2$, and each of the two
angular regions between them contains a bond of $H$ at $w$ (because $\Sigma_1\neq\Sigma_2$). By the Jordan curve
theorem, $\R^2\setminus\gamma$ has exactly two components and $\gamma$ is the boundary of each. Let $D$ be an open disc
about $w$ so small that $D\setminus\gamma$ is the union of the two open angular regions between the two radii of
$\gamma$ at $w$. Each region is connected, so it lies in one component; since $w$ is a boundary point of both
components, both meet $D$, so the two regions lie in different components. Hence $H\setminus\{w\}$ meets both
components of $\R^2\setminus\gamma$. But $H\setminus\{w\}$ is connected, since the graph $H-w$ is connected
and every bond of $H$ at $w$ is attached to it at its other end, and it misses $\gamma$. This is a contradiction.

Hence $|V(H)\cap V(H')|\ge|V(H)\cap V(P_B)|\ge2$.
\end{proof}

\begin{remark}
The margins in the definition of crossings are used in Step~2: they make $w$ an inner vertex of both paths. The
orientation of $\ell$ is used in Step~4: the end vertices of $P_B$ must lie on the boundary of $Q_\ell$. As a sanity
check (not a proof), an independent program sampled $4{,}000$ configurations of the bonds owned by a square and its
four neighbours, for $L=4$ and $p$ drawn from $\{0.75,0.80,0.85,0.90,0.95\}$ (pseudo-random seed $20261205$; rigidity
by rank modulo $2^{61}-1$). In all $7{,}816$ cases of two links through the middle square whose events both occurred,
the rigid components realizing the two events shared at least $12$ vertices.
\end{remark}

\section{From blocks to rigidity percolation}\label{sec:renorm}

\begin{proposition}\label{prop:renorm}
If $\pi_L(p)>0.8457$ for some $L\ge2$, then $\prig\le p$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:model}, the links $\ell$ with $E_\ell$ form a $1$-independent bond percolation model on $\Z^2$ in
which each link is open with probability $\pi_L(p)>0.8457$. By \cite[Theorem~1.3]{BJSS}, $p_{\max}(\Z^2)\le0.8457$,
where $p_{\max}(\Z^2)$ is the supremum of those $q$ for which some $1$-independent model on $\Z^2$ with every edge open
with probability at least $q$ does not percolate; so our model percolates: with positive probability there is an
infinite open component. We use only this, which is the definition of `percolates' in \cite{BJSS}, and not that a
given site lies in an infinite open component with positive probability; the passage to the origin below uses the
translation invariance of $\Pp$, not of the block model. On that event there is an infinite self-avoiding path of open links $\ell_1,\ell_2,\dots$,
consecutive links sharing a site. Choose a witness $H_i$ for each $E_{\ell_i}$. By Lemma~\ref{lem:glue},
$|V(H_i)\cap V(H_{i+1})|\ge2$, so by (R1) and induction $U_n=H_1\cup\dots\cup H_n$ is rigid for every $n$, and
$U=\bigcup_nU_n$ is rigid, because every finite subgraph of $U$ lies in some $U_n$. $U$ is infinite: the path visits
infinitely many squares, $H_i$ has vertices in each square of $\ell_i$, and a vertex lies in at most four squares.
The union of all rigid subgraphs of $K$ containing $U$ is rigid: any finitely many of them pairwise share $V(U)$, so
their union is rigid by (R1) and induction, and a finite subgraph of the union lies in the union of finitely many of
them, hence in a finite rigid subgraph of that rigid union, which is a finite rigid subgraph of the whole union. So it
is an infinite rigid component of $K$. Hence $\Pp(K$ has an infinite rigid component$)>0$; by countable
additivity some vertex $x$ lies in an infinite rigid component with positive probability, and by translation
invariance so does the origin. As this probability is nondecreasing in $p$ \cite[Section~4]{Hol98}, $\prig\le p$.
\end{proof}

\section{The computer-assisted bound}\label{sec:comp}

\subsection{Cylinder certificates}
Let $\mathcal B$ be a finite set of bonds and $E$ an increasing event depending only on the bonds in $\mathcal B$. For
disjoint $O,C\subseteq\mathcal B$ let $[O,C]$ be the cylinder event that all bonds of $O$ are open and all bonds of $C$
are closed; its probability is $p^{|O|}(1-p)^{|C|}$. A \emph{certificate} is a finite rooted tree whose nodes are
labelled by pairs $(O,C)$, the root by $(\emptyset,\emptyset)$, in which every node is a leaf or is \emph{good}. A good
node $(O,C)$ carries distinct bonds $w_1,\dots,w_k\in\mathcal B\setminus(O\cup C)$ with $[O\cup\{w_1,\dots,w_k\},C]
\subseteq E$, and its children are $(O\cup\{w_1,\dots,w_{i-1}\},\,C\cup\{w_i\})$, $i=1,\dots,k$.

\begin{lemma}\label{lem:cyl}
For a certificate, the cylinders $[O\cup\{w_1,\dots,w_k\},C]$ of its good nodes are pairwise disjoint and contained in
$E$. Hence, if $N_{o,c}$ is the number of good nodes with $|O|+k=o$ and $|C|=c$, then for every $p\in[0,1]$
\[
\Pp(E)\ \ge\ \LB(p):=\sum_{o,c}N_{o,c}\,p^o(1-p)^c .
\]
\end{lemma}

\begin{proof}
Every node's cylinder $[O,C]$ contains those of its children and its own good cylinder. The good cylinder has all
$w_i$ open; the $i$-th child has $w_i$ closed and, for $j>i$, the $j$-th child has $w_i$ open. So the good cylinder of
a node and the cylinders of its children are pairwise disjoint, and the claim follows by induction on the tree.
\end{proof}

For $E=E_\ell$ with $\ell$ horizontal and $\mathcal B=\Own(\ell)$, each good node of our certificates also carries a
vertex set $W$, and the inclusion $[O\cup\{w_1,\dots,w_k\},C]\subseteq E_\ell$ is certified by checking that the graph
$H$ of bonds of $O\cup\{w_1,\dots,w_k\}$ with both ends in $W$ is rigid and contains the four crossings: then $H$ is a
witness in every configuration of the cylinder. The certificate is produced by a recursive search: at a node, if
$E_\ell$ fails when all undecided bonds are open, the node is a leaf; otherwise the witness bonds $w_1,\dots,w_k$ are a
greedily minimized set of undecided bonds inside a rigid component that realizes the event. Nodes whose cylinder has
probability below a cutoff at a reference value $p_0$ are left as leaves. The search affects only which certificate is
produced, not its validity, and leaves (including those cut off) contribute nothing to $\LB$.

\subsection{\texorpdfstring{The certificate for $L=4$}{The certificate for L=4}}
For $L=4$, $\Own(\ell)$ has $96$ bonds on the $45$ lattice points of $Q_\ell$. The search with $p_0=0.94$ and cutoff
$3\cdot10^{-9}$ produced a tree with $284{,}150{,}620$ nodes, of which $18{,}049{,}990$ are good, $1{,}647{,}444$ are
leaves at which the event fails, and $264{,}453{,}186$ were cut off. The tree is stored as a compressed stream of
$43$~MB (SHA-256 \texttt{8dad810c\allowbreak 180142a1\allowbreak 854252dd\allowbreak 5d2b9808\allowbreak
9d2f2e45\allowbreak 94334fd2\allowbreak c53cd133\allowbreak ab403ff3}). The root is good with $53$ witness bonds; the
table $(N_{o,c})$ has $121$ nonzero entries, with $43\le o\le67$ and $0\le c\le6$, and is reproduced in
Appendix~\ref{app:table}.

The certificate was checked by two programs, each of which rebuilds the geometry of $Q_\ell$ itself, replays the tree
from the stream (so that the disjointness in Lemma~\ref{lem:cyl} holds by construction), checks at every good node
that the $w_i$ are distinct and undecided, and checks that the graph $H$ above contains the four crossings
(breadth-first search inside the strips) and is rigid. They differ in how rigidity is checked:
\begin{itemize}
\item the first computes the rank of $M_r(H)$ modulo the prime $2^{31}-1$ at fixed pseudo-random integer points $r$
  and requires rank $2|W|-3$; by Lemma~\ref{lem:rank} this proves rigidity;
\item the second, written without reading the code of the first checker or of the search (beyond the description of
  the file format), runs its own $(2,3)$-pebble game, a standard algorithm for independence in the sense of
  Section~\ref{sec:rigidity} \cite{LS08}, and requires an independent set of $2|W|-3$ bonds of $H$, which proves
  rigidity as in the last part of the proof of Lemma~\ref{lem:rank}. The index convention of the file (the order
  in which it numbers the lattice points and the bonds of $Q_\ell$) was determined by the second checker itself, by
  trying $48$ candidate conventions; every candidate is a bijection onto the lattice points and the bonds of
  $\Own(\ell)$, the event $E_\ell$ is defined geometrically, and $\LB$ depends only on the counts $N_{o,c}$, so this
  choice does not affect validity. As tests
  of the checker itself, a variant that deletes one witness bond rejected each of the first $200{,}000$ good nodes, and
  the first $20{,}000$ good nodes were also confirmed by rank modulo $2^{61}-1$.
\end{itemize}
Both checkers accepted all $18{,}049{,}990$ good nodes and printed the same table $(N_{o,c})$ as the search.

\begin{proposition}\label{prop:comp}
For $L=4$ and every $p\in[0,1]$, $\pi_4(p)\ge\LB_4(p):=\sum_{o,c}N_{o,c}\,p^o(1-p)^c$ with $(N_{o,c})$ as in
Table~\ref{tab:N}. Moreover $\LB_4(9426/10000)=0.84611871\ldots>8457/10000$.
\end{proposition}

\begin{proof}
The first statement is Lemma~\ref{lem:cyl} applied to the checked certificate. The value of $\LB_4$ at the rational
point $9426/10000$ was computed exactly in rational arithmetic by two separate scripts from the tables printed by the
two checkers.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Proposition~\ref{prop:comp}, $\LB_4(0.9426)>0.8457$. Since $\LB_4$ is a polynomial, hence continuous, there is
$p<0.9426$ with $\LB_4(p)>0.8457$; then $\pi_4(p)\ge\LB_4(p)>0.8457$, and Proposition~\ref{prop:renorm} gives
$\prig\le p<0.9426$.
\end{proof}

At $p=9425/10000$ the certificate does not suffice: $\LB_4(9425/10000)=0.84540957\ldots<0.8457$. ($\LB_4$ is only a
lower bound for $\pi_4$; see Remark~\ref{rem:mc}.)

\section{Remarks}\label{sec:remarks}

\begin{remark}[$L=3$]\label{rem:L3}
For $L=3$ ($54$ bonds, $27$ of the $28$ lattice points of $Q_\ell$ being met by them; the corner $(2L,L)$ never is)
the search ran to completion with no cutoff. It has $26{,}292$ good nodes, and
\[
\LB_3(p)=4p^{29}+280p^{31}-466p^{32}+2127p^{33}-5528p^{34}+6287p^{35}-5299p^{36}+5839p^{37}-13050p^{38}
\]
\[
\qquad\qquad+21902p^{39}-11213p^{40}-8902p^{41}+11077p^{42}-3057p^{43},
\]
with $\LB_3(1)=1$. The good nodes were checked by a separate program (rigidity by rank modulo $2^{61}-1$, crossings by
breadth-first search), and their pairwise disjointness by a third. $\LB_3(9761/10000)=0.84592056\ldots>0.8457$, so
$\prig\le0.9761$ by the argument above. Since the search was complete, $\LB_3=\pi_3$ provided its decisions at the
leaves are correct; these are not part of the certificate. An independent program, with its own pebble game and a
different decomposition ($44{,}763$ good and $529{,}071$ failing cylinders), found good and failing parts summing to $1$
identically, and the same polynomial for the good part.
\end{remark}

\begin{remark}[A conditional bound]\label{rem:kss}
K\"ohler-Schindler and Sulser \cite[Theorem~4]{KSS} prove $p_a^+(\Z^2)\le0.77$: every positively associated,
$1$-independent bond percolation model on $\Z^2$ with all marginals at least $p>0.77$ percolates. Our block model is
positively associated (Lemma~\ref{lem:model}(iv)) and $1$-independent in their sense, and $\LB_4(933/1000)=0.77069610
\ldots>0.77$, so their theorem would give $\prig\le0.933$ (and $\LB_3(9654/10000)=0.77039559\ldots>0.77$ would give
$\prig\le0.9654$). We state these bounds only conditionally: we have found \cite{KSS} only as an arXiv preprint
(version~1), and its upper bound rests on a floating-point computation (survival probabilities of boxes of width $20$)
whose treatment of rounding is not described; the stated margin there ($0.776$ against $0.77$) makes an error
unlikely, but we have not checked it.
\end{remark}

\begin{remark}[Room for improvement; numerical, not a proof]\label{rem:mc}
$\LB_4$ discards the cut-off cylinders, whose total probability at $p=0.94$ is about $0.102$; a Monte Carlo estimate
gives $\pi_4(0.94)\approx0.898\pm0.004$ ($20{,}000$ samples, two standard errors), against $\LB_4(0.94)=0.82713$. Interpolating Monte Carlo estimates of
$\pi_L$, the level $0.8457$ is crossed near $p=0.928$ for $L=4$, $0.855$ for $L=6$, $0.815$ for $L=8$, $0.741$ for
$L=16$ and $0.704$ for $L=32$. For larger $L$ we expect exact or certified evaluation to need a different algorithm than the
cylinder search, for instance a transfer-matrix method. The bound is also weakened by the ownership rule: in
$\Own(\ell)$ the vertices on the top and right sides of $Q_\ell$ have degree at most $2$, and the corner $(2L,L)$
degree $0$. We have not tried other ownership rules.
\end{remark}

\subsection*{Acknowledgments}
This work was carried out with the AI system Claude (Anthropic), which produced the construction, the proofs, the
computations and most of the text. The author takes full responsibility for the content.

\subsection*{Software Declaration}
The computations of Section~\ref{sec:comp} and of the remarks used only programs written for this work, in C and in
Python~3 with its standard library (exact rational arithmetic by the module \texttt{fractions}); no computer algebra
system, linear-programming solver or other mathematical software was used. The programs are: the search program that
writes the certificate for $L=4$ and the search for $L=3$ (C); the first checker for $L=4$ (C, rank modulo $2^{31}-1$);
the second checker for $L=4$ (C, its own pebble game) with its variant that deletes a witness bond, and a spot check
by rank modulo $2^{61}-1$ (Python); for $L=3$, the checker (Python), the disjointness test (C) and the independent
recount (C, with a Python script that forms the polynomial); scripts that evaluate $\LB_4$ (two, written separately) and $\LB_3$ in exact rational arithmetic (Python); the Monte Carlo program of
Remark~\ref{rem:mc} (C); and the sanity check of Lemma~\ref{lem:glue} mentioned after it (Python). The programs,
the certificates, their outputs and the commands that produce them are in \codeurl.

\clearpage
\appendix
\section{\texorpdfstring{The table for $L=4$}{The table for L=4}}\label{app:table}

\begin{table}[H]
\centering\small
\caption{$N_{o,c}$, the number of good cylinders of the $L=4$ certificate with $o$ open and $c$ closed bonds (blank:
$0$). Total $18{,}049{,}990$.}\label{tab:N}
\begin{tabular}{rrrrrrrr}
\toprule
$o\backslash c$ & $0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$\\
\midrule
43 &  &  &  &  & 2 & 36 & 180 \\
44 &  &  &  &  & 4 & 77 & 473 \\
45 &  &  &  & 3 & 68 & 651 & 3\,746 \\
46 &  &  &  & 6 & 136 & 1\,355 & 8\,730 \\
47 &  &  & 4 & 120 & 1\,634 & 13\,380 & 67\,342 \\
48 &  &  & 1 & 51 & 1\,109 & 13\,597 & 89\,334 \\
49 &  & 3 & 93 & 1\,310 & 12\,106 & 86\,007 & 399\,819 \\
50 &  &  & 17 & 560 & 8\,797 & 89\,818 & 408\,359 \\
51 &  & 2 & 96 & 2\,186 & 30\,284 & 289\,288 & 1\,021\,465 \\
52 &  & 1 & 46 & 1\,107 & 17\,990 & 213\,225 & 810\,872 \\
53 & 1 & 36 & 657 & 8\,343 & 84\,184 & 715\,947 & 2\,463\,374 \\
54 &  & 3 & 118 & 2\,390 & 33\,844 & 376\,001 & 1\,183\,814 \\
55 &  & 6 & 244 & 5\,026 & 70\,603 & 761\,933 & 2\,921\,526 \\
56 &  &  & 21 & 902 & 19\,550 & 286\,758 & 868\,604 \\
57 &  & 1 & 49 & 1\,231 & 21\,220 & 281\,671 & 952\,193 \\
58 &  & 1 & 46 & 1\,091 & 17\,988 & 232\,224 & 800\,257 \\
59 &  &  & 13 & 572 & 13\,047 & 205\,783 & 779\,951 \\
60 &  &  & 3 & 181 & 5\,169 & 96\,801 & 343\,487 \\
61 &  &  & 1 & 92 & 3\,170 & 66\,758 & 299\,308 \\
62 &  &  & 2 & 97 & 2\,513 & 45\,592 & 181\,755 \\
63 &  &  & 1 & 56 & 1\,595 & 30\,991 & 126\,322 \\
64 &  &  &  & 9 & 456 & 11\,745 & 52\,165 \\
65 &  &  &  & 1 & 170 & 6\,866 & 62\,400 \\
66 &  &  &  &  & 5 & 612 & 4\,497 \\
67 &  &  &  &  &  & 116 & 341 \\
\midrule
total & 1 & 53 & 1\,412 & 25\,334 & 345\,644 & 3\,827\,232 & 13\,850\,314 \\
\bottomrule
\end{tabular}
\end{table}

\end{document}